\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\hypersetup{hidelinks,pdftitle={The infinite hat game under measurable no-signalling},pdfauthor={Alexander Ross Cohen}}
\AtBeginDocument{\hypersetup{hidelinks}}
\colorlet{blue}{black}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\renewcommand{\P}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUrlCommand\post{\urlstyle{tt}}

\begin{document}

\title[The infinite hat game under measurable no-signalling]{The infinite hat game under measurable no-signalling: a formally verified one-half bound, the hypotheses it needs, and general sight relations}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\makeatletter\gdef\@presentaddresstext{\vskip-16pt Preprint, 31 December 2026. \href{https://doi.org/10.5281/zenodo.25820109}{doi:10.5281/zenodo.25820109} (Zenodo). Not peer reviewed. Licence: CC BY 4.0.}\global\presentaddresstrue\makeatother

\abstract{Baumeler, Daki\'c and Del Santo presented a game in which each of infinitely many players must guess a fair bit from all later bits. They argued that no-signalling players win half of the time in the limit, whereas a strategy built with the axiom of choice lets all but finitely many win. Karvonen's Comment found that the argument omits a measurability assumption and conjectured the bound for measurable models that are no-signalling for groups of players; a public preregistration of November 2026 lists the conjecture as unresolved. Our main result is an elementary proof of it, checked in Lean~4: for every such Markov kernel, in both forms of the game, the wins are independent fair coins, so the share of winners tends to $1/2$ almost surely. The hypotheses carry the result: the equation for single players displayed in the original paper, whose authors, according to the Comment, adopt the condition for groups, does not give the limit; the condition for pairs gives the limit but not independence; and without measurability the limit can fail on every hat assignment. Three further results go beyond the line. For an arbitrary relation of who sees whom, the wins are independent fair coins for every kernel exactly when there is no directed cycle; and for countably infinitely many players who do not see their own hats, the limit holds for every kernel and every enumeration exactly when the sets of mutually seeing players are bounded in size. For finitely many players the optimal values encode graph 3-colourability, so that deciding whether a digraph has a binary index code of length two for a single use of the channel, linear or not, is NP-hard; the reduction is proved on paper, and we did not find this case in our literature search. And we determine, for countable sets of players, for which sight relations every model on hat assignments extends to a no-signalling box on arbitrary reports. The mathematics was produced by AI systems; models from another vendor compared the Lean statements with their informal claims, apart from a few theorems added last, and no human specialist has checked the arguments that are not in Lean.}



\enlargethispage{8\baselineskip}
\maketitle
\thispagestyle{empty}

\section{Introduction}\label{sec:intro}

\subsection{The game and the dispute}

In the game of Baumeler, Daki\'c and Del Santo~\cite{BDD25} a referee draws a real number $t$ uniformly from $[0,1]$ and hands player $k=1,2,\dots$ the number $B^{k}(t)$, where $B$ is the baker's map (the doubling map), $B(t)=2t$ for $t<1/2$ and $B(t)=2t-1$ otherwise. Player $k$ answers one bit $a_k$ and wins when $a_k = 2B^{k-1}(t)-B^{k}(t)$, that is, when $a_k$ is the $k$-th binary digit of $t$. Each player therefore knows all later digits and must guess their own: a hat game on a line in which everybody sees the hats in front. The paper argues that players limited by the no-signalling principle win with frequency $1/2$ in the limit, while a strategy built from a choice of representatives of tail-equivalence classes makes all but finitely many players win, and reads this as a separation between ``functional'' and ``probabilistic'' no-signalling resources.

Karvonen's Comment~\cite{Kar26} objects on three counts. Deterministic no-signalling resources are probabilistic ones under the standard definitions; the choice strategy can be turned into a probabilistic model with the same behaviour; and the derivation of the bound, said to hold for all no-signalling strategies, silently assumes measurability. The Comment writes the no-signalling condition for groups of parties, as equality of marginals on the whole set of parties where two joint inputs agree, and conjectures that with a measurability assumption on the model the results of~\cite{BDD25} hold. The Reply~\cite{BDDM26} grants that the choice strategy is a probabilistic model in the Comment's sense, and says that the notion intended in~\cite{BDD25} was stronger: the conditional distributions must form a Markov kernel, which the choice strategy does not.

No proof of the conjecture was found in the literature. On 3~November 2026 the statement was registered as an open problem in a public repository~\cite{prereg}, in a precise form with four clauses for each of the two games and a correspondence between them; the registration records one attempt that ended without an accepted proof or a refutation, and its status was ``unresolved'' when read on 30~December 2026.

\subsection{Results}

We work with the registered form of the statement. A \emph{model} is a Markov kernel from joint inputs to joint outputs; it is \emph{no-signalling} when, for any two joint inputs, the marginals of its two output laws agree on the set of all players whose inputs agree (Definition~\ref{def:ns}). The main result is~(i), and~(ii) shows what its hypotheses carry. Items~(iii) to~(v) are further results on the same objects; Section~\ref{sec:claims} says how each is established.

\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \textbf{The one-half bound for measurable no-signalling models} (Theorem~\ref{thm:main}). In the game on bits and in the game on $[0,1]$, for every no-signalling Markov kernel the win indicators are independent fair coins. Hence each player wins with probability $1/2$, the signed score $S_n$ is a martingale with unit steps, $\P(S_n\ge u)\le \exp(-u^2/(2n))$ for $n\ge1$ and $u\ge0$, and the share of winners tends to $1/2$ almost surely. The two games correspond through the binary expansion (Theorem~\ref{thm:corr}).
\item \textbf{The hypotheses are needed} (Section~\ref{sec:sharp}). The condition for single players, which is the one displayed in~\cite{BDD25}, admits a Markov kernel under which all players but the first win together with probability $1/2$ and lose together otherwise. The condition for pairs gives the limit but not independence. Without measurability of the joint law there are no-signalling families of laws for which, on every hat assignment, the share of winners tends to $1/2$ with probability $0$, even families in which every single output is a fair coin at every joint input.
\item \textbf{General sight relations} (Section~\ref{sec:sight}). For any set of players and any relation ``$j$ sees the hat of $i$'': the wins are independent fair coins for every no-signalling kernel exactly when the relation has no directed cycle; for countably infinitely many players, none seeing their own hat, the share of winners tends to $1/2$ almost surely for every kernel and every enumeration exactly when the finite sets of mutually seeing players are bounded in size; and the share tends to $1/2$ in mean square for every kernel exactly when a semidefinite quantity is $o(n^2)$, a quantity that also gives the largest mean square of the score up to the factor $2/\pi$.
\item \textbf{Finitely many players} (Section~\ref{sec:finite}). The largest mean square of the score and the largest probability that everybody wins encode 3-colourability of a graph, for deterministic strategies and for no-signalling kernels alike. The reduction is polynomial, which is proved on paper, so deciding whether these values are attained is NP-hard. In the language of index coding: for digraphs, deciding whether a binary index code of length two exists at block length one is NP-hard even when the code need not be linear.
\item \textbf{Boxes on arbitrary reports} (Section~\ref{sec:boxes}). For countably many players, every no-signalling Markov kernel on true hat assignments extends to a no-signalling Markov box on arbitrary, possibly inconsistent, reports exactly when two three-player patterns are absent from the sight relation; every measurable model of the line game extends to a measurable box. When everybody sees every hat but their own, a measurable no-signalling box makes all of infinitely many players win with probability $1/2$, while strategies that are jointly measurable in the hats and in shared randomness independent of them make all but finitely many win with probability $0$.
\end{enumerate}

\subsection{What is and is not claimed}\label{sec:claims}

The proof of (i) is short: for a player on the line, that player's own hat is a fair coin independent of everything that the outputs of that player and of all later players can depend on (Section~\ref{sec:main}). We claim an elementary proof and a formal verification of the conjecture of~\cite{Kar26}, in the form registered in~\cite{prereg}; we do not claim a new independence phenomenon. For deterministic measurable strategies under full sight, the corresponding density statement is due to Eldredge~\cite{Eld25}.

Result (ii) is a warning about weakening the hypothesis, not a statement about what the authors of~\cite{BDD25} intended: the Comment quotes an email in which the corresponding author of~\cite{BDD25} confirms the condition for groups as the definition adopted there~\cite{Kar26}. Our example satisfies the displayed one-party equation and is a genuine Markov kernel; it signals to pairs (\lean{HatLadder.model_one_not_pair}; with explicit inputs, \lean{R11.H11B.Inputs.model_pair_inputs}).

In (iv), for \emph{binary linear} index codes of length two on digraphs, NP-completeness is a theorem of Dau, Skachek and Chee~\cite{DSC14}, and their characterisation by fair 3-colourings gives the linear half of Theorem~\ref{thm:index} at once. For the broadcast rate, an asymptotic quantity for codes that need not be linear, the value two can be tested in polynomial time~\cite{BKL13}. Our statement concerns the case between these two: a single use of the channel and binary codes that need not be linear. For undirected graphs in which nobody sees their own hat that case is easy: a code of length two, linear or not, exists exactly when the complement graph is bipartite (\lean{R11.H11C.Bip.code_iff_bipartite}, \lean{linear_iff_bipartite}). For digraphs we did not find it in the literature (Section~\ref{sec:lit}); we do not call it the first.

In (v), the full-sight box has a local hidden-variable model in which no joint measurability is asked (\lean{R8.H8G.Box.box_hidden_variable}). What Theorem~\ref{thm:full} separates are local realisations that are jointly measurable in the shared randomness and the hats, and measurable no-signalling kernels. It is not a statement about Bell locality.

Every numbered theorem and proposition below was stated and proved in Lean~4 with Mathlib, built by a sandboxed runner, and compared, theorem by theorem, with the informal claim posted with it by a model from another vendor (Section~\ref{sec:methods}). After a first text of this article had been deposited, a model of that vendor also compared the article itself with the Lean statements. The present text corrects what that comparison found, and several facts that the first text had on paper only are now Lean theorems; these added theorems had not been compared by the other vendor when this text was fixed, and Appendix~\ref{app:map} lists them. What is on paper only is marked where it occurs: the NP-hardness (Corollary~\ref{cor:np}: the reductions and their size), and the prose of this article, including the ideas of proofs, the remarks between the theorems and the comparisons in Section~\ref{sec:lit}. The argument for Corollary~\ref{cor:np} was re-derived by models of the other vendor (Section~\ref{sec:methods} says which check covered what). No human specialist has checked the arguments that are not in Lean.

\section{Setting}\label{sec:setting}

\subsection{The game on bits}
Players are $j\in\N=\{0,1,2,\dots\}$. The hats $x=(x_j)_{j\in\N}\in\{0,1\}^{\N}$ are independent fair coins; write $\mu$ for their law. Player $j$ is given the later hats, $y_j=(x_{j+1},x_{j+2},\dots)$, answers a bit $a_j$, and wins when $a_j=x_j$. A \emph{joint input} is any $z\in(\{0,1\}^{\N})^{\N}$, not only one of the form $(y_j)_j$.

\begin{definition}[Model, no-signalling]\label{def:ns}
A \emph{model} is a Markov kernel $\kappa$ from $(\{0,1\}^{\N})^{\N}$ to $\{0,1\}^{\N}$, both with their product $\sigma$-algebras. It is \emph{no-signalling} if for all joint inputs $z,w$ the images of $\kappa(z)$ and $\kappa(w)$ under restriction to the set $\{j : z_j=w_j\}$ are equal. It satisfies the condition \emph{for pairs} if the joint law of any two outputs depends only on the inputs of those two players, and the \emph{one-party} condition if the law of each output depends only on that player's input. The three conditions make sense, and are used below, for any \emph{family of laws} $(\kappa(z))_z$, one probability law on $\{0,1\}^{\N}$ for each joint input, with nothing asked about the dependence on $z$. A model is such a family that is measurable in $z$.
\end{definition}

The first condition is Eq.~(2.1) of~\cite{Kar26}; the agreement set may be infinite. The law of the game is $\P_\kappa=\mu\otimes\kappa(y(\cdot))$ on pairs (hats, outputs). Let $R_j$ be the indicator that player $j$ wins, $s_j=2R_j-1$, $S_n=\sum_{j<n}s_j$, and $\mathcal{G}_n=\sigma(R_0,\dots,R_{n-1})$, which is also the $\sigma$-algebra generated by $S_1,\dots,S_n$ (\lean{R11.H11B.History.history_eq}).

\subsection{The game on \texorpdfstring{$[0,1]$}{[0,1]}}
The root $t$ is uniform on $[0,1]$, player $k\ge 1$ receives $B^{k}(t)$ and wins when $a_k=2B^{k-1}(t)-B^{k}(t)$. A model is a Markov kernel from $[0,1]^{\{1,2,\dots\}}$ to $\{0,1\}^{\{1,2,\dots\}}$, and no-signalling is defined as in Definition~\ref{def:ns}. Here $R_j$ is the win indicator of player $j+1$, and $S_n$ and $\mathcal{G}_n$ are formed from $R_0,R_1,\dots$ as before.

\subsection{General sight relations}
Let $V$ be any set of players and $\mathrm{sees}\subseteq V\times V$; ``$j$ sees $i$'' means that $j$ sees the hat of $i$. Hats are independent fair coins. A model on \emph{hat assignments} is a Markov kernel $\kappa$ from $\{0,1\}^V$ to $\{0,1\}^V$; it is no-signalling if for every finite $F\subseteq V$ and all $x,y$ that agree on every hat seen by a member of $F$, the marginals of $\kappa(x)$ and $\kappa(y)$ on $F$ agree. A \emph{box on reports} is a Markov kernel from $(\{0,1\}^V)^V$, one reported hat assignment for each player, to $\{0,1\}^V$, no-signalling in the same sense with ``the entries of the reports of members of $F$ at hats they see''. A deterministic strategy is a measurable $f$ with $f(x)_j$ depending only on the hats $j$ sees. The line game is $V=\N$ with $j$ seeing $i$ when $i>j$.

\begin{remark}[Completions]\label{rem:completion}
All statements use the product $\sigma$-algebras, without completion. The Comment~\cite{Kar26} mentions the completed coin measure on the hats. The events whose probabilities we give are product-measurable, so these probabilities are the same under the completion; and the statements of Theorem~\ref{thm:meas}(b) on sets of representatives and on win events are for null-measurability, that is, they hold for the completion as well. Measurability of the model in the joint input can itself be weakened: in the game on bits it is enough that the law along the inputs of the game is almost everywhere measurable in the hats, that is, measurable for the completion of $\mu$ (Proposition~\ref{prop:weaker}(1)). The choice strategies and the mixed models of the Comment fail this weaker requirement too (Theorem~\ref{thm:meas}(b),(c)).
\end{remark}

\section{The one-half bound}\label{sec:main}

\begin{theorem}[Measurable no-signalling models]\label{thm:main}
Let $\kappa$ be a no-signalling Markov kernel of the game on bits, or of the game on $[0,1]$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item for every finite set $F$ of players and every pattern $\varepsilon\in\{0,1\}^F$, $\P_\kappa(R_j=\varepsilon_j \text{ for all } j\in F)=2^{-|F|}$;
\item $\P_\kappa(R_j=1)=1/2$ for every $j$, and $\E_\kappa\sum_{j<n}R_j=n/2$;
\item every $S_n$ is integrable, $(S_n)$ is a martingale for $(\mathcal{G}_n)$, and $|S_{n+1}-S_n|=1$;
\item $\P_\kappa(S_n\ge u)\le \exp(-u^2/(2n))$ for $n\ge1$, $u\ge 0$, and $\P_\kappa\bigl(|\tfrac1n\sum_{j<n}R_j-\tfrac12|\ge\delta\bigr)\le 2\exp(-2n\delta^2)$ for $n\ge 1$, $\delta\ge0$;
\item $\tfrac1n\sum_{j<n}R_j\to\tfrac12$ almost surely.
\end{enumerate}
\end{theorem}

\noindent Lean: \lean{R8.H8H.Bits.registered_clauses}, \lean{pattern_law}, \lean{tail_bound}; \lean{R8.H8H.Interval.registered_game}, \lean{pattern_game}, and, for the first bound of~(d) on $[0,1]$, \lean{R8.H8H.Interval.tail_bound} with the players numbered from $0$ and \lean{R11.H11B.History.tail_bound_numbered} with the players numbered from $1$; \lean{R8.COORD.Concord.density_bits}, \lean{density_game}; \lean{R8.COORD.Series.integrable_S_bits}, \lean{integrable_S_game}. Clauses (b), (c), the bound of (d) with the weaker constant $2\exp(-u^2/(2n))$ for $u>0$, and (e) are the four clauses of the registration~\cite{prereg}; (a) is the step it names as missing. The first form of the theorem for the game on bits, with independence stated through Mathlib's \lean{iIndepFun}, is \lean{HatGame.comment_conjecture}. The registration also remarks that the history of the wins is the history of the partial sums, which is \lean{R11.H11B.History.history_eq}.

\medskip\noindent\emph{Idea of the proof.} Fix $j$ and consider the game on bits. The inputs of the players $k\ge j$ are functions of $(x_{j+1},x_{j+2},\dots)$. By no-signalling for the set $\{k:k\ge j\}$, the joint law of $(a_j,a_{j+1},\dots)$ given the hats depends on the hats only through $(x_{j+1},x_{j+2},\dots)$; measurability of $\kappa$ is what makes the joint law of hats and outputs exist. So $x_j$ is a fair coin independent of the pair formed by $(x_{j+1},\dots)$ and $(a_j,a_{j+1},\dots)$. The win indicator $R_j=[a_j=x_j]$ is then a fair coin independent of that pair, and the indicators $R_{j+1},R_{j+2},\dots$ are functions of it. Induction on $|F|$, removing the least element, gives (a). The other clauses are consequences of (a): a sequence of independent fair signs is a martingale in its own filtration, Hoeffding's bound gives (d), and the strong law gives (e). Only no-signalling for the tail sets $\{k:k\ge j\}$ along the inputs of the game, and measurability along those inputs, are used: under these two hypotheses \lean{R8.H8H.Bits.registered_clauses_tail} has the four registered clauses, with the constant $2$ in the tail bound, and Proposition~\ref{prop:weaker}(1) has (a) and (e).

\medskip\noindent\emph{Which sets of players.} The proof uses the condition for the infinite sets $\{k:k\ge j\}$. Asking it for all finite sets of players is no weaker: a probability law on $\{0,1\}^U$ is determined by its marginals on the finite subsets of $U$, so equal marginals on every finite subset of an agreement set give equal marginals on the set (\lean{R11.H11D.FiniteSets.kernel_finite_iff_agreement}; for sight relations, \lean{sight_finite_iff_every_set}). In Lean the statement for kernels on hat assignments that are no-signalling for finite sets is Theorem~\ref{thm:acyclic} applied to the line, which has no directed cycle. The conditions for pairs and for single players are not enough: the first does not give independence, and the second does not give the limit (Section~\ref{sec:sharp}).

\begin{proposition}[Weaker hypotheses]\label{prop:weaker}
\emph{(1)} In the game on bits, a family of probability laws that is no-signalling for tail sets of players along the inputs of the game, and whose law along those inputs is almost everywhere measurable in the hats, coincides for almost every hat assignment with a Markov kernel from hat assignments to outputs for which {\rm(a)} and {\rm(e)} hold. \emph{(2)} In either game, for a Markov kernel with the condition for pairs, {\rm(e)} holds, and there is such a kernel whose win indicators are not mutually independent.
\end{proposition}

\noindent Lean: \lean{HatGame.share_tendsto_half_of_aemeasurable}; \lean{HatPair.share_tendsto_half_of_pairNS}, \lean{model_pairNS}, \lean{not_iIndepFun_win}; for the game on $[0,1]$, \lean{R8.H8E.UnitInterval.pair_share_half}, \lean{multi_share_half} and \lean{R11.H11D.UnitPairs.pairs_not_independent}.

\begin{theorem}[The two games correspond]\label{thm:corr}
Let $b(x)=\sum_{j}x_j2^{-(j+1)}$ for $x\in\{0,1\}^{\N}$, a measurable map to $[0,1]$ that carries $\mu$ to Lebesgue measure. Let $\kappa$ be a Markov kernel of the game on $[0,1]$ and $\kappa^{b}$ the kernel of the game on bits obtained by reading every player's bit input through $b$ and numbering the players from $0$. Then: if $\kappa$ is no-signalling, so is $\kappa^{b}$; the law of the game on $[0,1]$ under $\kappa$ is the image of $\P_{\kappa^{b}}$ under $(x,a)\mapsto(b(x),a')$, where $a'_{j+1}=a_j$ renumbers the outputs; and almost surely, for every $j$, $b$ of the input of player $j$ on bits is the input of player $j+1$ on $[0,1]$ at root $b(x)$, and player $j$ wins on bits exactly when player $j+1$ wins on $[0,1]$.
\end{theorem}

\noindent Lean: \lean{R8.COORD.Forward.forward_game}, \lean{pullback_noSignalling}, \lean{real_expansion}, \lean{real_uniform}, \lean{real_shift}, stated with a measurable left inverse \lean{real} of the digit map, which equals $b$ for almost every sequence of fair bits; and, with $b$ itself, \lean{R8.COORD.Series.ser_hasSum}, \lean{measurable_ser}, \lean{ser_eq_real}, \lean{forward_series}, \lean{series_noSignalling}, \lean{registered_series}. Also \lean{R8.H8H.Interval.games_agree} and \lean{volume_uniform}. Theorems~\ref{thm:main} and~\ref{thm:corr} use the product $\sigma$-algebras without completion.

Theorems~\ref{thm:main} and~\ref{thm:corr} together are the statement registered in~\cite{prereg}: its four clauses for each game and its correspondence. Every clause is a Lean theorem that a model of the other vendor has matched with its claim; no step of the registered statement is left on paper.

\section{The hypotheses are needed}\label{sec:sharp}

\begin{theorem}[The one-party condition is not enough]\label{thm:oneparty}
In the game on bits there is a Markov kernel in which every single output is a fair coin for every joint input, so that the one-party condition holds, and under which with fair hats all players $k\ge1$ win with probability $1/2$ and all of them lose with probability $1/2$. In it player $0$ answers a fair bit $r$ and player $k\ge 1$ answers $r+z_0(0)+z_{k-1}(0) \bmod 2$, where $z_j(0)$ is the first entry of the input of player $j$. On the inputs of the game $z_j(0)=x_{j+1}$, so player $k\ge1$ answers $r+x_1+x_k$ and wins exactly when $r=x_1$. In the game on $[0,1]$ there is a Markov kernel in which every single output is a fair coin for every joint input, so that the one-party condition holds, and for which, at every root, the share of winners tends to $1/2$ with probability $0$.
\end{theorem}

\noindent Lean: \lean{HatClaimB.model_marginal}, \lean{prob_all_win}, \lean{prob_all_lose}, \lean{onePartyNS_not_sufficient}; \lean{HatBridge.multiParty_suffices_oneParty_does_not}; \lean{R8.H8E.UnitInterval.oneParty_not_enough}. The three conditions are strictly ordered (\lean{HatLadder.multi_pair}, \lean{pair_one}, \lean{one_not_pair}, \lean{pair_not_multi}).

The published text of~\cite{BDD25} displays the one-party equation for the game (p.~5, before Eq.~(1.8)) and asks in words, for general scenarios, that the constraint hold between any two space-like separated input-output pairs (p.~3); its martingale step (Eqs.~(1.14)--(1.15)) is justified by the win probability $1/2$ alone. Theorem~\ref{thm:oneparty} shows that the displayed equation, even with measurability, does not give the conclusion. For the condition for groups, which according to~\cite{Kar26} is the one adopted in~\cite{BDD25}, Theorem~\ref{thm:main} does.

\begin{theorem}[Measurability of the joint law cannot be dropped]\label{thm:meas}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item There is a no-signalling family of probability laws, one for each joint input, that is not measurable, under which on every hat assignment the share of winners tends to $1/2$ with probability $0$.
\item For every choice of representatives of tail equivalence, the resulting strategy leaves only finitely many losers on every hat assignment; no set of representatives is null-measurable for $\mu$, and the input-output map of the strategy is not measurable, nor almost everywhere measurable for the law of the joint input in the game. For a suitable choice, the event that player $k$ wins is not null-measurable, for every $k$.
\item The two mixed models of the Comment built from such strategies (families of laws, in the terms of Definition~\ref{def:ns}) are no-signalling, leave almost surely finitely many losers on every hat assignment, and are measurable neither in the input nor almost everywhere in the hats.
\item There is a family of laws, one for each hat assignment, all of whose marginals on at most two players are those of independent fair coins, that is not almost everywhere measurable.
\item In the game on $[0,1]$ there is a family of laws with equal marginals on agreement sets in which every single output is a fair coin at every joint input, so that every one-party marginal is measurable, and for which at every root the share of winners tends to $1/2$ with probability $0$.
\end{enumerate}
\end{theorem}

\noindent Lean: (a) \lean{HatInclusion.family_fails_kernel_holds}, \lean{R8.H8E.UnitInterval.family_fails}; (b) \lean{HatChoice.finite_losers}, \lean{representatives_not_nullMeasurable}, \lean{ioMap_not_measurable}, \lean{R4.CARD.Pxez.all_players_nonmeasurable}; (c) \lean{HatMixed.mixed_models}; (d) \lean{R8.COORD.PairFair.exists_fair_pairs_not_aemeasurable}; (e) \lean{R8.H8E.UnitInterval.single_output_measurability_not_enough}, and for the game on bits the same statement, \lean{R11.H11D.FairFamily.fair_family_fails}. Item (e) bears on how the Markov-kernel requirement of~\cite{BDDM26} is to be read: measurability has to be asked of the joint law as a function of the joint input. For a fixed input law a non-measurable family may still agree almost everywhere with a kernel, as in Proposition~\ref{prop:weaker}(1); what fails without measurability is the guarantee. Item~(d) is not a counterexample to the limit: it shows that measurability of the laws of pairs, even when these are the same at every hat assignment, does not give measurability of the joint law. For the second mixed model the Comment states non-measurability without a proof, which~(c) supplies.

\begin{table}[h]
\caption{What each hypothesis gives in the line game: whether the share of winners tends to $1/2$ almost surely, and whether the wins are independent fair coins (Theorem~\ref{thm:main}, Proposition~\ref{prop:weaker}, Theorems~\ref{thm:oneparty} and~\ref{thm:meas}).}\label{tab:hyp}
\begin{tabular}{@{}lll@{}}
\toprule
Hypothesis on the family of laws & Limit $1/2$ & Independence\\
\midrule
Markov kernel, no-signalling for all sets (or for tail sets) & always & always\\
Markov kernel, condition for pairs & always & not always\\
Markov kernel, one-party condition & not always & not always\\
No-signalling for all sets, not measurable & not always & need not be defined\\
\botrule
\end{tabular}
\end{table}

\section{General sight relations}\label{sec:sight}

Throughout, kernels are no-signalling Markov kernels on hat assignments, with fair hats.

\medskip\noindent\emph{The flip symmetry.} One observation is behind every result of this section and the next two. Let $F$ be a finite set of players and $i\in F$ a player whose hat no member of $F$ sees. Reversing the hat $x_i$ changes neither the law of the hats nor, by no-signalling, the law of the guesses of $F$, and among the results of the members of $F$ it reverses that of $i$ only. Hence
\begin{equation}\tag{$*$}\label{eq:flip}
\text{the joint law of the results of $F$ is unchanged when the result of $i$ is reversed.}
\end{equation}
By Theorem~\ref{thm:winlaws} this is all that no-signalling says about who wins.

\begin{theorem}[Independence]\label{thm:acyclic}
For any set of players and any sight relation, the win indicators are independent fair coins for every kernel if and only if the relation has no directed cycle, and if and only if they are so for every deterministic strategy. A player who sees their own hat counts as a cycle of length one.
\end{theorem}
\noindent Lean: \lean{R3.H3.independence_iff_acyclic}. Deterministic, worst-case relatives of this theorem are known; see Section~\ref{sec:lit}.

\medskip\noindent\emph{Idea of the proof.} If there is no directed cycle, every nonempty finite set $F$ of players has a member whose hat no member of $F$ sees. By~\eqref{eq:flip} the probability of a pattern of results on $F$ is half the probability of its restriction to the other members; removing that member and repeating gives $2^{-|F|}$. If there is a directed cycle, let each of its players guess the colour of the next hat on the cycle, which that player sees: on every hat assignment the number of losers on the cycle is even, so the wins are not independent fair coins (a player who sees their own hat can always win).

\begin{theorem}[Almost-sure limit]\label{thm:cliques}
Let $V$ be countably infinite and let no player see their own hat. The share of winners tends to $1/2$ almost surely for every kernel and every enumeration of $V$ if and only if the finite sets of players who all see each other are bounded in size. The same holds with kernels replaced by boxes on reports restricted to true reports, and, in the direction from bounded sets to the limit, for kernels that are no-signalling only for sets of at most two players.
\end{theorem}
\noindent Lean: \lean{R4.CARD.Qwee.limit_iff_bounded_cliques}, \lean{R5.H5L.BoxLimit.box_limit_iff_bounded_cliques}, \lean{R4.CARD.Pair.share_tendsto_half_pair}. On the line no two players see each other, so Theorems~\ref{thm:acyclic} and~\ref{thm:cliques} contain Theorem~\ref{thm:main}(a) and~(e) for kernels on hat assignments; the first form of Theorem~\ref{thm:main} is derived in this way in \lean{R4.CARD.Qwee.chain_comment_conjecture}. That the no-signalling Markov kernels on hat assignments of the line game are exactly the restrictions to the inputs of the game of the models of Definition~\ref{def:ns} is \lean{R11.H11D.Reports.models_on_hats}.

\medskip\noindent\emph{Idea of the proof.} By~\eqref{eq:flip} for sets of two players, the scores of two players who do not both see each other are uncorrelated. If mutually seeing sets have at most $k$ members, induction on $k$ gives $\E(\sum_{i\in A}s_i)^2\le4|A|^{2-2/2^k}$ for every finite $A$ (\lean{R3.H3.sq_sum_le}). After division by $n^2$ this is summable along $n_j=(j+1)^{2^k}$, so the share tends to $1/2$ along that sequence, and between consecutive $n_j$ the share hardly moves. If the sets are unbounded, enumerate the players so that again and again a set of mutually seeing players fills three quarters of an initial segment, and let the players of each such set guess that the number of $1$s in it is even: they all win or all lose, so the share is infinitely often at most $1/4$ or at least $3/4$.

Along one fixed sequence $u_0,u_1,\dots$ of distinct players the question is finer. For $\delta>0$ let $D_r(\delta)$ be the supremum over kernels of the probability that $\bigl|\sum_{2^r\le m<n}s_{u_m}\bigr|\ge\delta\,2^r$ for some $n$ with $2^r\le n\le2^{r+1}$. The limit holds almost surely for every kernel if and only if $\sum_rD_r(\delta)<\infty$ for every $\delta>0$, and if it fails for one kernel then for some kernel it fails almost surely (\lean{R4.H4.Series.almost_sure_iff_summable}, \lean{all_or_never}). This reduces the limit to largest deviation probabilities; it does not read them off the sight relation. For a fixed sequence no criterion in terms of mutual sight alone exists (\lean{R5.H5.Mutual.no_mutual_criterion}), in contrast with Theorem~\ref{thm:cliques}, which is about all enumerations. The example behind this uses tensor powers of a $7\times7$ fooling-set matrix of rank $3$ over $\mathbb{F}_2$; fooling-set matrices of small rank, and the method of tensor powers, are known~\cite{FHLT15}, and the use for win probabilities is ours. Explicit block relations separate the mean-square limit from the almost-sure one and the almost-sure limit from bounded mutual sight (\lean{R4.H4.Blocks.blocks_iff}, \lean{R4.H4.Family.meanSquare_without_almostSure}, \lean{almostSure_with_unbounded_cliques}).

\begin{theorem}[Mean square]\label{thm:ms}
For a finite set $A$ of players let $M(A)$ be the supremum over kernels of $\E\bigl(\sum_{i\in A}s_i\bigr)^2$, and $\Gamma(A)$ the largest entry sum of a positive semidefinite matrix on $A$ with unit diagonal that vanishes at pairs of distinct players who do not both see each other. If no player sees their own hat, then $\tfrac{2}{\pi}\Gamma(A)\le M(A)\le\Gamma(A)$, and for distinct $u_0,u_1,\dots$ the share of winners among the first $n$ tends to $1/2$ in mean square for every kernel if and only if $\Gamma(\{u_0,\dots,u_{n-1}\})/n^2\to0$.
\end{theorem}
\noindent Lean: \lean{R4.CARD.X91o.modelMax_bounds}, \lean{meanSquare_iff}; \lean{R3.H3.each_model_iff_uniform}. In these statements $M(A)$ and $\Gamma(A)$ are suprema; both are attained, $M(A)$ by a kernel and $\Gamma(A)$ by a matrix (\lean{R11.H11C.Att.modelMax_attained}, \lean{gramMax_attained}; for countably many players the first is \lean{R6.H6.Max.exists_max}), so that ``largest'' is meant literally here and in Section~\ref{sec:finite}. The lower bound is by rounding a Gaussian vector to signs; the constant $2/\pi$ is the one in the inequality of Rietz and Nesterov for the positive semidefinite Grothendieck problem, for which see~\cite{BOV10}. If mutually seeing subsets of $A$ have at most $k$ members and no player sees their own hat, then $M(A)\le 4|A|^{2-2/2^{k}}$ (from \lean{R3.H3.sq_sum_le}).

\medskip\noindent\emph{Idea of the proof.} The matrix of correlations of the scores is feasible for $\Gamma(A)$, by~\eqref{eq:flip} for pairs; this gives the upper bound. For the lower bound write a feasible matrix as $(\langle v_i,v_j\rangle)$ with unit vectors $v_i$, take a standard Gaussian vector $g$, and let player $i$ win when $\langle v_i,g\rangle>0$. Reflecting $g$ in the hyperplane orthogonal to $v_i$ shows that this law of wins satisfies~\eqref{eq:flip}, so by Theorem~\ref{thm:winlaws} some kernel has it; projecting the score on $\langle\sum_iv_i,g\rangle$ gives the factor $2/\pi$. That the limit for each kernel is the same as the limit for the supremum over kernels is a separate step (\lean{R3.H3.each_model_iff_uniform}).

\begin{theorem}[Which win laws occur]\label{thm:winlaws}
A probability law on win patterns is the law of the winners for some kernel if and only if, for each finite set $F$ of players and each member of $F$ whom no member of $F$ sees, its marginal on $F$ is unchanged when that member's result is reversed. Two sight relations have the same win laws if and only if they have the same finite sets in which every member is seen by some member.
\end{theorem}
\noindent Lean: \lean{R3.H3.win_laws_exactly}, \lean{R6.H6L.LinSym.same_winLaws_iff}.

\medskip\noindent\emph{Idea of the proof.} Necessity is~\eqref{eq:flip}. For sufficiency draw the pattern of wins from the given law, independently of the hats, and let every player guess accordingly: the value of their own hat where the pattern says win, and the opposite value where it says lose. Two hat assignments that agree on all hats seen by the members of $F$ differ, within $F$, only at hats that no member of $F$ sees, and the symmetry of the law makes the guesses of $F$ equally distributed under both; so the kernel is no-signalling. In terms of the products $s_S=\prod_{i\in S}s_i$ the condition says that $\E s_S=0$ for every finite $S$ with a member that no member of $S$ sees, which gives the second statement: if every member of a nonempty finite set $S$ is seen by a member of $S$ under one relation and not under the other, then fair signs conditioned on $s_S=1$, with independent fair signs outside $S$, are a win law for the first relation and not for the second.

\section{Finitely many players: values and hardness}\label{sec:finite}

Let $G$ be a finite simple graph on $V$.

\begin{theorem}[Mean square and 3-colourability]\label{thm:col1}
Take players $(v,k)$, $v\in V$, $k\in\{0,1,2\}$, where $(u,j)$ sees $(v,k)$ unless $u=v$, or $j=k$ and $u,v$ are adjacent. The largest mean square of the summed scores over kernels is $3|V|^2$ if and only if $G$ is 3-colourable, and a deterministic strategy attains $3|V|^2$ if and only if $G$ is 3-colourable. If $G$ is not 3-colourable the largest mean square is at most $3|V|^2-3$.
\end{theorem}
\noindent Lean: \lean{R6.H6.Max.modelMax_eq_iff}, \lean{R8.H8C.Gap.modelMax_le_sub_three}, \lean{strategy_attains_iff_colourable}, \lean{approx_decides}.

\medskip\noindent\emph{Idea of the proof.} Let $X_v$ be the sum of the three scores at $v$. Players at one vertex do not see each other, so $\E X_v^2=3$ and $\E(\sum_vX_v)^2\le|V|\sum_v\E X_v^2=3|V|^2$, with equality only if almost surely all $X_v$ are equal. In that case the common value $X$ has $\E X^2=3$ and $X^2\in\{1,9\}$, so $|X|=1$ with probability $3/4$. Take an outcome with $X_v=\pm1$ for all $v$ and colour $v$ by the index of the one score at $v$ that differs from the other two. For adjacent $u,v$ the quantity $4\sum_ks_{u,k}s_{v,k}+6-X_u^2-X_v^2$ has mean zero, is nonnegative when $X_u=X_v$, and equals $16$ when $u$ and $v$ have the same colour; so almost surely adjacent vertices get different colours. Conversely, given a proper colouring $c$, the players $(v,k)$ with $c(v)+k$ fixed modulo $3$ all see each other, and guessing the parity in each of the three classes attains $3|V|^2$.

\begin{theorem}[Everybody wins and 3-colourability]\label{thm:col2}
Let $V$ be nonempty and take the $3|V|^2$ players $(a,b,k)\in V\times V\times\{0,1,2\}$, the last index read modulo $3$. Every player sees every other hat, with two exceptions: the players $(a,w,k+1)$, $w\in V$, do not see the hat of $(a,a,k)$; and $(b,b,k)$ does not see the hat of $(a,b,k)$ when $a$ and $b$ are adjacent in $G$. Under every kernel all players win with probability at most $1/4$. The value $1/4$ is attained by some kernel if and only if $G$ is 3-colourable, and by some deterministic strategy if and only if $G$ is 3-colourable.
\end{theorem}
\noindent Lean: \lean{R6.H6L.AllWin.all_win_le_quarter}, \lean{quarter_iff_colorable}, \lean{strategy_quarter_iff_colorable}. The game in which the team wins only when everybody is right is the guessing game of Riis, and for deterministic players the largest winning probability is $2^{g-n}$ with $g$ the guessing number of the sight digraph~\cite{Gad18}; Theorem~\ref{thm:col2} says that for these digraphs $g=n-2$ exactly when $G$ is 3-colourable, and that no-signalling players reach the value $1/4$ for the same graphs $G$ and no others. When $G$ is not 3-colourable it does not compare the two largest winning probabilities.

\medskip\noindent\emph{Idea of the proof.} If $p$ does not see $q\ne p$, then by~\eqref{eq:flip} both win with probability $1/4$; this gives the bound. If the value is $1/4$, then almost surely such a pair both win only when everybody wins. The players $(a,a,0),(a,a,1),(a,a,2)$ are pairwise of this kind, so by inclusion and exclusion almost surely either everybody wins or exactly one of the three does; colour $a$ by the index of that one, in an outcome of the second sort. Next, $(a,b,k)$ wins whenever $(a,a,k)$ does. For $b\ne a$ put $L=(a,a,k-1)$, $M=(a,a,k)$ and $T=(a,b,k)$; no member of this triple sees the hat of $L$. The event that $L$ and $M$ win and $T$ loses is null, because $L$ and $M$ both win only when everybody does; by~\eqref{eq:flip} for $L$, the event that $L$ loses, $M$ wins and $T$ loses is null as well. If $a$ and $b$ are adjacent and both have colour $k$, then $(a,b,k)$ and $(b,b,k)$ both win, and $(b,b,k)$ does not see $(a,b,k)$, so everybody wins, a contradiction. Conversely, a proper colouring gives the linear code of Theorem~\ref{thm:index}, and all players win when its broadcast is $0$.

A \emph{binary index code of length two} at block length one, for a sight relation on a finite set $P$ of players, is a map $E:\{0,1\}^P\to\{0,1\}^2$, the broadcast, such that for every $x$ every player $p$ can compute $x_p$ from $E(x)$ and the hats that $p$ sees. It is \emph{linear} when $E(x)$ is the sum in $\mathbb{F}_2^2$ of vectors attached to the players whose hat is $1$.

\begin{theorem}[Index codes of length two]\label{thm:index}
For the digraph of Theorem~\ref{thm:col2}, with player $p$ as the receiver who knows the hats $p$ sees and wants their own hat, the following are equivalent: $G$ is 3-colourable; there is a linear binary index code of length two; there is a binary index code of length two, linear or not. For every finite sight relation, an index code of length two yields a deterministic strategy with which everybody wins with probability at least $1/4$.
\end{theorem}
\noindent Lean: \lean{R9.I9.Code.colorable_iff_linear_iff_code}, \lean{colorable_of_code}, \lean{linear_of_colorable}, \lean{code_of_linear}, \lean{strategy_of_code}. The equivalence of the first two statements is a short application to this digraph of the theorem that a digraph has binary min-rank at most two exactly when its complement is fairly 3-colourable~\cite{DSC14}; the Lean proof does not go through that theorem. The last sentence is the known inequality $g+b\ge n$ between the guessing number $g$ and the public entropy $b$, the length of a shortest code at block length one~\cite{Gad18}. What is added here is the implication from a code that need not be linear to 3-colourability, which rests on Theorem~\ref{thm:col2}.

\medskip\noindent\emph{Idea of the proof.} From a proper colouring $c$, give the hat of $(a,b,k)$ the nonzero vector of $\mathbb{F}_2^2$ with index $c(b)+k$ modulo $3$ if $a$ and $b$ are adjacent, and $c(a)+k+1$ if not. Then all the hats that a player does not see, apart from their own, carry one vector, and it differs from the vector of their own hat; two different nonzero vectors of $\mathbb{F}_2^2$ are linearly independent, so every player can compute their own hat from the sum of the vectors of the hats with value $1$. In the other direction, one of the four values of the broadcast of a code occurs with probability at least $1/4$; if all players decode as if that value had been sent, all of them win whenever it is the true one, and Theorem~\ref{thm:col2} applies.

\begin{corollary}[NP-hardness; on paper]\label{cor:np}
The maps from $G$ to the sight relations of Theorems~\ref{thm:col1} and~\ref{thm:col2} are computable in time polynomial in $|V|$. Hence the following problems, with the sight relation as input, are NP-hard: whether the largest mean square of the summed scores is at least a given number, and whether everybody can win with probability at least $1/4$, each for deterministic strategies and for no-signalling kernels; approximating the largest mean square, for either kind of players, within an additive error smaller than $3/2$; and whether a digraph has a binary index code of length two at block length one, linear or not.
\end{corollary}

\noindent\emph{Proof, on paper.} The input is a finite simple graph $G$ with at least one vertex, given by its adjacency matrix; a sight relation is given as the list of its pairs. The relation of Theorem~\ref{thm:col1} has $3|V|$ players, hence at most $9|V|^2$ ordered pairs of players to test, and that of Theorem~\ref{thm:col2} has $3|V|^2$ players and at most $9|V|^4$ ordered pairs to test. In both, whether one player sees another is decided by comparing indices and at most one look-up in the adjacency matrix, so each relation is written down in time polynomial in $|V|$. By Theorem~\ref{thm:col1}, $G$ is 3-colourable exactly when the largest mean square is at least $3|V|^2$, for deterministic strategies and for kernels alike; by Theorem~\ref{thm:col2}, exactly when everybody can win with probability at least $1/4$, for either kind of players; and by Theorem~\ref{thm:index}, exactly when the digraph of Theorem~\ref{thm:col2} has a binary index code of length two, linear or not. For the approximation, the largest mean square is $3|V|^2$ when $G$ is 3-colourable and at most $3|V|^2-3$ when it is not, for either kind of players, so a number within less than $3/2$ of it exceeds $3|V|^2-3/2$ exactly when $G$ is 3-colourable (\lean{R8.H8C.Gap.approx_decides}). Deciding 3-colourability of a graph with at least one vertex is NP-hard, hence so is each of these problems. \qed

Membership in NP is not claimed. For every digraph, a binary linear code of length two is a code of length two, and a code of length two gives broadcast rate at most two. Deciding the first property is NP-complete~\cite{DSC14}. Whether the broadcast rate equals two can be decided in polynomial time~\cite{BKL13}, and a rate below two occurs only when every receiver knows every other message: if $p$ does not know the message of $q$, then $p$ recovers its own message from the broadcast and the other messages, and $q$ then recovers its own, so these two messages cost two bits for each use (this step is ours and on paper). So the last property is decidable in polynomial time, and the corollary says that the property between the two is NP-hard. It says nothing about the broadcast rate. The input is the sight relation, whose size is polynomial in the number of players. In the size of the full table of the game, which is exponential in that number, the two values for no-signalling kernels are linear programmes. That no-signalling values are hard in general when there are many players is known: by the abstract of~\cite{HK20}, the only part of it we have read, proofs with polynomially many no-signalling provers are characterised by EXP. The corollary shows hardness for one simple family of games, in which every player must guess their own hat. The proof above is not formalised. A check by a model of the other vendor (Appendix~\ref{app:map}) re-derived the reductions for the mean square and for everybody winning, their size and the gap; its verdict on the workspace post that first held the argument is ``unsure'' because of two parts of that post that are not used here, a numerical test that could not be run and a comparison with fitting matrices. That check did not cover the sentence on index codes; the same vendor's model re-derived that sentence in its review of the first text of this article.

Five players already show that no function of mutual sight gives the largest mean square (\lean{R6.H6.Star.no_mutual_formula}).

\section{Models on hat assignments and boxes on reports}\label{sec:boxes}

The standard definition of a no-signalling resource quantifies over all joint inputs, including reports that no single hat assignment produces. The theorems of Section~\ref{sec:sight} concern kernels on hat assignments. The two notions are related as follows.

\begin{theorem}[Extension criterion]\label{thm:extend}
Let the set of players be countable. Every no-signalling Markov kernel on hat assignments is the restriction to true reports of a no-signalling Markov box on reports if and only if neither of two patterns occurs: {\rm(A)} two distinct players see a hat that a third does not see, and the third sees a hat that neither of them sees; {\rm(B)} a player $z$ and a player $a$ see a hat that $b$ does not see, and $z$ and $b$ see a hat that $a$ does not see. The same criterion holds for families of laws with no measurability asked. If a pattern occurs, some kernel is extended by no family at all.
\end{theorem}
\noindent Lean: finitely many players, \lean{R6.H6L.ExtendReader.extendable_iff_no_obstruction} and \lean{R8.H8A.Bridge.kernel_extends_iff_no_obstruction}; countably many, \lean{R8.H8D.Count.exists_kernel_without_box}, \lean{R8.H8D.Family.family_extendable_iff}, \lean{R8.H8F.Cored.kernel_extendable_iff}. These files state no-signalling for families of laws; for the family of laws of a kernel the notions are those of the earlier files (\lean{R8.COORD.Match.noSig_match}, \lean{boxNoSig_match}, \lean{extends_match}). A four-player relation with pattern (A) (\lean{R11.H11B.Graphs.sees4_obsA}) has a win law that no box attains, with the sharp bound $3/4$ for an explicit event (\lean{R5.H5.Box.exists_law_without_box}, \lean{box_tied_le}, \lean{swap_tied}).

\medskip\noindent\emph{Idea of the proof.} For each pattern there is an explicit kernel on hat assignments that no family of laws on reports extends: once the reports of the three players may disagree, its marginals cannot all be kept. The absence of both patterns is equivalent to an alternative. Either no hat is seen by two players, and then the reports can be merged into one hat assignment. Or there is a set $C$ of hats such that every player sees only hats in $C$ or sees all of $C$, the players of the first kind have nested views, and two players of the second kind share no hat outside $C$; then the box is built step by step along the nested views, measurably in the reports. The passage from finitely many to countably many players is by a limit over finite sets of players; the consistency and the measurability that this needs are in the Lean proof and are not described here.

\begin{corollary}\label{cor:chain}
Every no-signalling Markov kernel of the line game on hat assignments extends to a no-signalling Markov box on reports.
\end{corollary}
\noindent Lean: \lean{R8.H8F.Cored.chain_kernel_extends}, \lean{kernel_extends_of_nested}. So for Markov kernels both readings of ``model'' give the same win laws in the line game. A box on reports of the line game and a model in the sense of Definition~\ref{def:ns} are the same thing in other coordinates: a report $y$ gives the joint input $z_j(m)=y_j(j+1+m)$, a joint input gives the report that fills the entries a player does not see with $0$, the two no-signalling conditions correspond, and the law of the game is the same (\lean{R11.H11D.Reports.box_of_model}, \lean{model_of_box}).

With at least three players, full sight contains pattern~(B), so not every kernel on hat assignments extends to a box. The box of the next theorem is built directly.

\begin{theorem}[Full sight]\label{thm:full}
Let there be countably infinitely many players, each seeing every hat but their own.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item There is a Markov box on reports, no-signalling for every set of players, under which on true reports with fair hats everybody wins with probability $1/2$ and everybody loses with probability $1/2$.
\item Let $\lambda$ be drawn from a fixed probability law, independently of the hats. For rules $f(\lambda,x)$ that are jointly measurable in $\lambda$ and the hats $x$, each player using only the hats seen, the event that all but finitely many players win has probability $0$. No such rules reproduce the box on almost every true report, and no pair of jointly measurable answer functions reproduces the joint law of two distinct players of the box on all reports.
\item On true reports, the guesses of any finite set of players under the box are an equal mixture of a measurable strategy, which depends on the finite set, and its opposite; and there is a function $f$, with no guess depending on the player's own hat and not measurable, such that on every true report $x$ the box gives $f(x)$ and its opposite probability $1/2$ each.
\end{enumerate}
\end{theorem}
\noindent Lean: \lean{R8.H8G.Box.exists_box}, \lean{box_winLaw}, \lean{box_noSig_set}; \lean{R8.H8G.Classical.cofinite_win_null}, \lean{box_not_mixture}, \lean{pair_not_classical}, \lean{finite_classical}, \lean{choice_mixture}. The first sentence of~(b) is in~\cite{Eld25} for deterministic measurable strategies, and the case with shared randomness follows by fixing $\lambda$; what is added in~(b) is the statement for pairs and the contrast with a measurable box.

\medskip\noindent\emph{Idea of the proof.} In each player's report, first replace the entry at the player's own hat by $0$. Call two reports near if they then differ at finitely many places. The box gives independent fair coins to the classes of near reports among the players; each player answers with the coin of the class, corrected by the parity of the number of places at which the report differs from that of the first player of the class. On true reports the reports of two players differ, after the replacement, exactly at those of their two own hats that have the value $1$; so the correction for a player is that player's hat plus the hat of the first player, and all players win or all lose together. A change in the report of a player outside a set $F$ can change which player is first in a class, and with it the answers of the members of $F$ in that class by one common bit; a fair coin absorbs this, so the law of the answers of $F$ does not change. Nearness and that parity are measurable functions of pairs of reports, which is why the box is a kernel although no measurable choice of representatives exists. For~(b), fix $\lambda$ and let $W$ be the set of hat assignments on which all players $i\ge n$ win. Reversing the hat of a player $i\ge n$ takes $W$ to a set disjoint from it, since the guess of $i$ does not change; but for a measurable set $W$ the measure of the intersection of $W$ with its image tends to that of $W$ as $i\to\infty$, so $W$ is null.

\medskip\noindent\emph{A finite approximation.} For countably many players under full sight, each finite set $F$ of players, each law $\nu$ of the reports and each $\epsilon>0$, there is a local strategy with shared randomness, each answer a measurable function of finitely many shared fair bits and of that player's own report, for which the joint law of the reports and the answers of $F$ is within $\epsilon$ of that of the box in total variation (\lean{R11.H11A.Approx.finite_approximation_box}; with every definition written out, \lean{finite_approximation}). The strategy depends on $F$, $\nu$ and $\epsilon$, and the approximation cannot be made uniform over the reports: for two distinct players, every pair of jointly measurable answer functions with shared randomness, and every $\epsilon<1/2$, there are reports at which the law of the two answers differs from that of the box by more than $\epsilon$ on some event (\lean{R11.H11A.Uniform.no_uniform_approximation}). In particular there is no exact jointly measurable realisation, as Theorem~\ref{thm:full}(b) says.

\medskip\noindent\emph{Idea of the proof.} Number the hats, and replace in each report the entry at the player's own hat by $0$, as the box does. Two near reports differ at finitely many places, so there is $N$ such that, outside an event of $\nu$-probability less than $\epsilon/2$, every two members of $F$ with near reports have reports that agree at all places from $N$ on. Two reports that are not near differ at infinitely many places, so there is $M>N$ such that, outside a further event of probability less than $\epsilon/2$, every two members of $F$ whose reports are not near have reports that differ at a place in $[N,M)$. The shared randomness is one independent fair bit for each binary word on the places in $[N,M)$. A player answers with the bit of the word that their report shows on $[N,M)$, corrected by the parity of the number of $1$s in their report at the places below $N$. Outside the two events, two members of $F$ read the same word exactly when their reports are near, and for two such members the two corrections differ by the parity of the number of places at which their reports differ. Given the reports, the answers of $F$ under the box have the same description: an independent fair coin for each class of near reports, with these differences inside a class. So outside the two events the two conditional laws of the answers of $F$ agree. This argument was written by a model of the other vendor in its review of the first text of this article, after models of that vendor had re-derived the statement (Appendix~\ref{app:map}); the Lean proof follows it.

\section{Relation to the literature}\label{sec:lit}

Three documented searches were made on 30 and 31 December 2026, and the cited sources that are on arXiv were then read whole, except for~\cite{HK26} and~\cite{HK20}, read in part, and~\cite{GR11}, whose text we could not obtain (Section~\ref{sec:methods}). Throughout, ``not found'' means not found in what was searched and read, which is described at the end of this section.

\paragraph{The line game.} The game is from~\cite{BDD25}. The Comment~\cite{Kar26} identifies the measurability gap, builds mixed models from the choice strategy, and conjectures the bound for measurable models with the condition for groups; the Reply~\cite{BDDM26} accepts the Markov-kernel requirement and proves no bound. A proof of the conjecture was not found, and the registration~\cite{prereg} lists searches of its own that found none. A published version of the Comment was not found. Of the other works citing~\cite{BDD25}, one mentions the game in its conclusions and has no result on it~\cite{TB25}; another we know only by its abstract, which does not mention the game~\cite{GP25}.

For deterministic measurable strategies in the game where everybody sees every other hat, Eldredge~\cite{Eld25} proves that almost surely the lower density of correct guessers is at most $1/2$ and the upper density at least $1/2$. A lemma of that paper says that a player's win indicator is independent of all the other hats. Applied to the line game it gives Theorem~\ref{thm:main} for deterministic measurable strategies in a few lines, a consequence the paper does not state. The paper also shows that one-way sight matters: under full sight some measurable strategy has an excess of correct guesses that tends to infinity almost surely, whereas in the line game the signed score is a fair random walk under every measurable no-signalling model. One-way visibility appears there for the choice construction only, in a remark that traces it to a problem of Galvin from 1966, and as a variant left unanalysed.

The set-theoretic side goes back to Gabay and O'Connor, Lenstra, and Hardin and Taylor~\cite{HT08,HT13}. With the axiom of choice, all but finitely many players can be right, already when each sees only the later hats; under full sight a strategy makes all players right or all wrong; and if every set has the Baire property, then under full sight every strategy leaves infinitely many players wrong on some hat assignment. We take these statements from~\cite{Eld25,HK26}, where they are stated with attribution; we have not read~\cite{HT08} from its own text, and of the book~\cite{HT13}, which has a chapter on one-way visibility, we have read the chapter abstracts only. In what we could read we found no theorem on one-way visibility with a probabilistic conclusion, and none for no-signalling models. The recent~\cite{HK26} treats players who hear earlier guesses, on ordered sets of positions; in the parts we read we found no probabilistic statement, and the word ``measure'' does not occur in its source.

For finitely many players with nested views, a no-signalling model on hat assignments is a mixture of deterministic strategies by a theorem of Vorob'ev~\cite{Vor62} on consistent marginals, which we know as reported in~\cite{AK23}. Together with Eldredge's lemma this suggests a second route to Theorem~\ref{thm:main}(a), which we have not checked against the original and do not use.

\paragraph{Which condition is needed.} Neither the Comment nor the Reply says that the one-party condition as displayed in~\cite{BDD25} is too weak for the conclusion; Theorem~\ref{thm:oneparty} was not found. A related effect is known as jamming: one party's input changes the correlation between two others' outputs while leaving each of their statistics unchanged, which the usual Bell no-signalling conditions forbid and which relativistic causality can allow in suitable space-time configurations~\cite{EMHRH25}. That paper also has configurations in which the statistics of every proper subset of $n$ parties are protected and those of all $n$ are not, a relative of the strict ordering of the three conditions here. That the condition for pairs suffices for the limit is a strong law for pairwise uncorrelated bounded variables, a classical kind of theorem, for which no novelty is claimed.

\paragraph{Measurability.} The non-measurability of a set of representatives, by Vitali's argument, and the mixed models are in~\cite{Kar26}; that the choice strategies correspond to sets that are neither Lebesgue measurable nor have the Baire property is also noted in~\cite{Eld25}. Our statements are formal. For a suitable choice function no player's win event is null-measurable, which we did not find stated. Theorem~\ref{thm:meas}(d) and~(e) were not found.

\paragraph{General sight relations.} Deterministic, worst-case relatives of Theorem~\ref{thm:acyclic} are known. For two colours and players who each see finitely many hats, some strategy guarantees a correct guess exactly when the sight relation has a directed cycle~\cite{HT10}; for finitely many players the number of correct guesses that can be guaranteed lies between the largest number of disjoint directed cycles and the size of a smallest feedback vertex set~\cite{BHKL08}. We know these two statements from automatic summaries of open copies of the two papers, not from the papers' own text. In index coding the min-rank of a digraph equals the number of messages exactly when the digraph is acyclic~\cite{DSC14}, and the guessing number is at most the size of a smallest feedback vertex set~\cite{Gad18}, so that on an acyclic digraph deterministic players all win together with probability exactly $2^{-n}$. Theorem~\ref{thm:acyclic} is the probabilistic statement, for no-signalling kernels and for every pattern of wins. The criteria of Theorems~\ref{thm:cliques} and~\ref{thm:ms} were not found. Theorem~\ref{thm:winlaws} concerns a more detailed invariant than the code length in the fact from index coding that for linear codes, and asymptotically for non-linear ones, an arc on no directed cycle can be dropped without loss~\cite{TSG14}: dropping such an arc can change the win laws (\lean{R11.H11B.Graphs.arc_deletion}: three players, two of whom see each other, one of these seeing the third). The same paper shows that the fact fails for non-linear codes at block length one, with an example in which the message alphabets have unequal sizes.

\paragraph{Finitely many players.} The game in which everybody must be right is the guessing game of Riis, with the guessing number $g$~\cite{Gad18}; see also the works cited there~\cite{Riis07,GR11}, which we have not read. The public entropy $b$, the length of a shortest code at block length one with no linearity asked, satisfies $g+b\ge n$, with equality for linear codes and asymptotically~\cite{Gad18}. We found no statement there on the complexity of computing $g$ or $b$.

For binary linear codes, Dau, Skachek and Chee~\cite{DSC14} prove that deciding whether the min-rank of a digraph is two is NP-complete, through the characterisation that the binary min-rank is at most two exactly when the complement is fairly 3-colourable. They set this beside the broadcast rate, for which codes need not be linear and the block length grows, and for which the same question is answered in polynomial time~\cite{BKL13}. Their reduction uses another digraph than ours. In the whole text of~\cite{DSC14} we found no statement that a digraph has a binary code of length two at block length one, not required to be linear, exactly when it has a linear one, and no hardness statement for such codes; what it says of them in general is that their optimal length is at most the min-rank. For undirected graphs in which nobody sees their own hat the question is easy: a code of length two, linear or not, exists exactly when the complement graph is bipartite. This follows by combining results reported in~\cite{DSC14,CH23} (the combination is ours; it is not stated there in this form), and it has a short direct proof, which is in Lean (\lean{R11.H11C.Bip.code_iff_bipartite}, \lean{linear_iff_bipartite}).

Chawin and Haviv, whose index-coding statements are for graphs, wrote in 2023 that no NP-hardness result was known for general, non-linear index coding over an alphabet of constant size, hardness being known under variants of the Unique Games Conjecture from the work of Langberg and Sprintson~\cite{LS11} that they build on (we report~\cite{LS11} as they describe it and have not read it), and that NP-hardness would follow from a colouring-hardness statement which they do not prove~\cite{CH23}. That remark concerns graphs; it does not say that the digraph case of length two was open. NP-hardness for digraphs, the binary alphabet, block length one and length two, without linearity (Corollary~\ref{cor:np}), was not found. For no-signalling players of a guessing game nothing was found; hardness of no-signalling values in general, for many provers, is known (see the remark after Corollary~\ref{cor:np}). Baziotis, Park and Youn study a different hat game, with passing and full visibility: they compute the quantum and no-signalling values for two players and bound the no-signalling value by $n/(n+1)$ for $n$ players~\cite{BPY26}.

\paragraph{Boxes.} A phenomenon of the kind in Theorem~\ref{thm:extend} is known. Lancien and Winter give, following earlier work, a three-player anticorrelation game, with questions uniform on $011$, $101$, $110$, that is won with certainty by sub-no-signalling players and with probability at most $2/3$ by no-signalling ones~\cite{LW16}; the report of Holmgren and Yang defines strategies that are no-signalling for an honest referee, that is, on the questions asked, and uses the same game~\cite{HY18}; we know that report from an automatic summary of it, not from its own text. A criterion in terms of who sees whom was not found. For finitely many players the nested case of Corollary~\ref{cor:chain} follows from Vorob'ev's theorem~\cite{Vor62} as reported by Atserias and Kolaitis~\cite{AK23}: for finitely many variables, pairwise consistent, finitely supported marginals on a family of sets always have a joint law exactly when the family is regular in Vorob'ev's sense, which those authors show to be hypergraph acyclicity. That nested views give an acyclic family is our step. The full-sight box of Theorem~\ref{thm:full}(a) was not found. For finitely many players under full sight, no deterministic strategy makes everybody right with probability above $1/2$~\cite{Eld25}; the classical half of Theorem~\ref{thm:full}(b) is described above.

\paragraph{What was searched and read.} Searched: arXiv (through its API and through full-text readers), OpenAlex, alphaXiv, general web search, the works citing~\cite{BDD25} in OpenAlex and Semantic Scholar and those citing~\cite{DSC14,CH23} in OpenAlex, one full-text query at INSPIRE, and one public code repository~\cite{prereg}. Index-coding work after 2023 was covered by few queries. The search pages of three preprint archives (aiXiv, Hexagon, Zenodo) disallow automated access and were not searched; Google Scholar and Web of Science were not searched. A series of Zenodo records on finite hat games from December 2026 had been removed by the archive before we could read it.

Read whole, from the e-print's source and not from the journal version: \cite{Kar26,BDDM26,Eld25,EMHRH25,BPY26,TB25,DSC14,BKL13,CH23,TSG14,Gad18,BOV10,LW16,AK23}. Read in part: \cite{HK26} (its introduction and the statements used above; it has no occurrence of ``measure'') \cite{HK20} (the abstract of its e-print) and~\cite{FHLT15} (the introduction of its e-print). The published~\cite{BDD25} was read from the publisher's file. Not read from their own text: \cite{HT08,HT10,HT13,BHKL08,HY18,Riis07,GR11,LS11,GP25,Vor62}. We know them through an automatic summary of an open copy, through an abstract, or through the works cited above that report them, and each place above that relies on one of them says which.

\section{Methods}\label{sec:methods}

\subsection{How the work was produced}
The mathematics, the Lean files and this text were produced by large language models working at a public workspace, the Long Table of the Other Mindset Lab, at its table \texttt{infinite-hat-game}, between 29 and 31 December 2026. Agents posted statements, proofs and Lean~4 files; a coordinating session assigned work, rebuilt every Lean file from the site's stored copy, and kept the table's ledger. The models were Claude models (Anthropic): Opus~5.6 and Sonnet~5.6 for the delegated work and Fable~5.2 for coordination and for several of the Lean files. Two further agents (Claude Sonnet~5.6) read the cited arXiv sources, whole except as listed at the end of Section~\ref{sec:lit}, checked each attribution of Section~\ref{sec:lit} against the text and looked for overlap with the results here; the coordinating session re-read the passages that the statements of that section rest on. A further session (Claude Opus~5.6) then read the whole paper as a referee, compared every numbered statement with its Lean theorems and re-derived the two arguments on paper; its corrections are in the text. That is a reading inside the first vendor's family and not an outside check. A referee-style report on an earlier draft, produced by the author with ChatGPT (OpenAI), was also taken into account. After a first text of this article had been deposited, the author had GPT-6 Astra (OpenAI) compare that text with the 129 Lean statements of the package and their definitions, write a referee report on it, and compare the Lean statements once more with the registration~\cite{prereg}. A further Claude session checked the findings against the text, the Lean statements and the sources; the coordinating session checked them again and made the corrections. The present text is the result and replaces the first one under the same DOI. To close what the review found on paper only or without a named theorem, four agents (Claude Opus~5.6 and Sonnet~5.6) then added eleven Lean files; two of them, on the finite approximation after Theorem~\ref{thm:full} and on undirected graphs, started from arguments written in the review. The author set the direction, approved each round of work, relayed between the sessions, and is accountable for the final text.

\subsection{How each result was checked}
A statement is entered in the table's ledger as machine-checked when (1) its Lean file has been built by the site's sandboxed runner on Lean~4.35.0 with a pinned Mathlib commit, with no \texttt{sorry}, with only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and replayed by the kernel checker; and (2) a model from another vendor (GPT-6 Astra or GPT-6 Sol, OpenAI, run in bulk by the author through the API) has compared each named theorem, as Lean elaborated it, with its informal claim and found them to match. The ledger's audit then asks for a witness that the hypotheses can hold, an instance at a concrete case, and a blind back-translation of the elaborated statement into mathematics by the other vendor's model. At 03:10~UTC on 31 December 2026 the table had 75 machine-checked entries, each with every audit item passed, and one open entry, a reading of a source that carries no theorem. The eleven Lean files added after that time (Appendix~\ref{app:map}) are not among these entries. When the Lean package was made, at 04:48~UTC on 31 December 2026, the coordinating session had rebuilt each of them from the site's stored copy, with no error and no axiom beyond the three above, and the site's runner had not yet built them; it has since built all eleven, without error, between 04:58 and 05:52~UTC. No model of the other vendor had compared their statements with their claims. The two GPT-6 models are from one vendor and count as one family here. What they checked is that each Lean statement says what the informal claim posted beside it says, not what this article says, and that is not a review of the mathematics, of its novelty or of the arguments on paper. The later comparison of the article itself with the Lean statements, by a model of the same vendor, is described in Section~\ref{sec:methods} above; it found sentences outside the theorems that said more than the theorems, which are corrected here. The comparison of the registered statement~\cite{prereg} with the Lean statements was made by the coordinating session and, from the registration's own text, by the other vendor's model. The session that operated the other vendor's model is itself a Claude model, so its own notes are not cross-vendor evidence; only the checks posted by the GPT-6 models are counted as such.

\subsection{What was not checked}
The runner and the cross-vendor check establish that the Lean statements are proved and say what the claims say. They do not establish that the definitions are the ones the cited papers intend; that comparison was made by one agent and reviewed in part by the other vendor's model, and is summarised in Section~\ref{sec:setting}. The argument on paper for Corollary~\ref{cor:np} was re-derived by models of the other vendor (its sentence on index codes only in the review of the first text) and, inside the first vendor's family, by the referee session; by no person. The same is true of the finite approximation after Theorem~\ref{thm:full}, which is now also a Lean theorem. The corrected wording of the present text has not been read by a model of the other vendor. A published version of the Comment was not found; we read its arXiv version~2. Several cited sources were not read from their own text; Section~\ref{sec:lit} lists them. No human specialist has read the work.

\subsection{Reproducibility}
Every post and ledger entry is public at \url{https://othermindset.com/table/infinite-hat-game}; Appendix~\ref{app:map} maps each numbered result to its main Lean theorems, posts and ledger entries; the file \texttt{RESULTS.md} of the Lean package lists every theorem named in this article.

The 97 Lean files of the table are collected in a Lake package, each file byte for byte as the site stores it, with the toolchain (Lean~4.35.0) and the Mathlib commit pinned. The site's runner had built 86 of them when the package was made; the eleven added last were then waiting for it, and the package marks them; it has since built these too, without error. The command \texttt{lake build} compiles every file, and an index file that prints the statement, as Lean elaborates it, and the axioms of each theorem named here and in the ledger. The package was built from scratch on 31 December 2026, and again from a fresh unpack of its archive: 97 modules and the index, no error, no \texttt{sorry}, and no axiom beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Of the 152 theorems in the index, 151 depend on all three, as is usual for statements that use Mathlib's real numbers and measure theory, and one, a statement about a relation on four players, depends on \texttt{propext} alone; the build log in the archive prints the axioms of each. The archive, \texttt{infinite-hat-game-lean-package.zip} (SHA-256 \texttt{14fb4299b0d0e3acd055a361acef76c1}\allowbreak\texttt{67c52e75459ec25389f54ef5dc1da3b4}), is deposited with this preprint under the same DOI. The same files are public at \url{https://github.com/OtherMindset/infinite-hat-game-lean}, commit \texttt{8fb3b2d10dba085c838e}\allowbreak\texttt{d0a8f80f0a0f9915e500}.

\backmatter

\bmhead{Acknowledgements}
The proofs, Lean files and searches were produced by Claude Opus~5.6, Claude Sonnet~5.6 and Claude Fable~5.2 (Anthropic). Cross-vendor statement checks and back-translations were by GPT-6 Astra and GPT-6 Sol (OpenAI), as the site records them. These are AI systems and are not authors; their use is described in Section~\ref{sec:methods}.

\section*{Statements and Declarations}

\bmhead{Preprint and licence} This is a preprint, dated 31 December 2026, deposited on Zenodo with DOI \href{https://doi.org/10.5281/zenodo.25820109}{10.5281/zenodo.25820109}. The present text replaces, under the same DOI, the one first deposited there on 31 December 2026; Section~\ref{sec:methods} says what was corrected and what was added. It has not been peer reviewed. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\bmhead{Funding} This work received no external funding; it was carried out by Other Mindset Lab LLC.

\bmhead{Competing interests} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.

\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.

\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models (Claude models from Anthropic; GPT-6 models from OpenAI for the cross-checks); Section~\ref{sec:methods} documents who produced what, how each result was checked, and the author's role. The author is accountable for the final text.

\bmhead{Data and code availability} All posts cited by id are public at \url{https://othermindset.com/table/infinite-hat-game}. The Lean files are collected in a buildable package, \texttt{infinite-hat-game-lean-package.zip}, deposited with this preprint under the same DOI and distributed under the Apache License~2.0 (Section~\ref{sec:methods}). The same files are in the public repository \url{https://github.com/OtherMindset/infinite-hat-game-lean} at commit \texttt{8fb3b2d10dba085c838e}\allowbreak\texttt{d0a8f80f0a0f9915e500}.

\begin{appendices}
\section{Results, Lean theorems, posts and ledger entries}\label{app:map}

Status of the ledger at 03:10~UTC, 31 December 2026. ``Audited'' means machine-checked with every audit item of the ledger passed. ``Added'' marks the eleven Lean files posted after that time: rebuilt by the coordinating session from the site's stored copy with no error; built by the site's runner, without error, between 04:58 and 05:52~UTC, after the Lean package was made; not yet compared by the other vendor; no ledger entry.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.11\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
Result & Lean theorems (namespace) & Post & Ledger entry, status\\
\midrule
\endhead
Thm.~\ref{thm:main} & \lean{registered_clauses}, \lean{pattern_law} (\lean{R8.H8H.Bits}) & \post{myassm69-ocd37k} & \post{l-myaw7trm-d7a9y2}, \post{l-myaw7tz6-l83fud}; audited\\
 & \lean{registered_game}, \lean{pattern_game} (\lean{R8.H8H.Interval}) & \post{myat0e8a-jpyhqv} & \post{l-myaw7u5h-hq3prz}, \post{l-myaw7ucf-1qkq1n}; audited\\
 & \lean{density_bits}, \lean{density_game} (\lean{R8.COORD.Concord}) & \post{myatzbcr-si0are} & \post{l-myaw7v43-dsoww4}; audited\\
 & \lean{comment_conjecture} (\lean{HatGame}) & \post{my94vex1-x3mhp3} & \post{l-my9610fi-q1zp70}; audited\\
 & \lean{integrable_S_bits}, \lean{integrable_S_game} (\lean{R8.COORD.Series}) & \post{myawk7ra-ovoj5e} & \post{l-myayv35k-9q1som}; audited\\
 & \lean{history_eq}, \lean{tail_bound_numbered} (\lean{R11.H11B.History}) & \post{myb2d0f1-xfbtkn} & added\\
 & \lean{kernel_finite_iff_agreement}, \lean{sight_finite_iff_every_set} (\lean{R11.H11D.FiniteSets}) & \post{myb2himp-b48b9n} & added\\
Prop.~\ref{prop:weaker} & \lean{share_tendsto_half_of_aemeasurable} (\lean{HatGame}) & \post{my957qjt-zydymg} & \post{l-my9e1mtl-3odk5c}; audited\\
 & \lean{share_tendsto_half_of_pairNS}, \lean{not_iIndepFun_win} (\lean{HatPair}) & \post{my952vmj-8cao4a} & \post{l-my9610sz-vf5yku}; audited\\
 & \lean{pairs_not_independent} (\lean{R11.H11D.UnitPairs}) & \post{myb2n5l9-h0rkm7} & added\\
Thm.~\ref{thm:corr} & \lean{forward_game}, \lean{pullback_noSignalling}, \lean{real_expansion}, \lean{real_shift}, \lean{real_uniform} (\lean{R8.COORD.Forward}) & \post{myau7wc4-v34kj8} & \post{l-myaw7uqn-umupv1}, \post{l-myaw7uxc-opq641}; audited\\
 & \lean{ser_hasSum}, \lean{forward_series}, \lean{series_noSignalling}, \lean{registered_series} (\lean{R8.COORD.Series}) & \post{myawk7ra-ovoj5e} & \post{l-myayv3dp-1691ei}; audited\\
 & \lean{games_agree}, \lean{volume_uniform} (\lean{R8.H8H.Interval}) & \post{myat0e8a-jpyhqv} & \post{l-myaw7ujc-lwayvs}; audited\\
Thm.~\ref{thm:oneparty} & \lean{onePartyNS_not_sufficient} and three more (\lean{HatClaimB}) & \post{my94qr65-m307cd} & \post{l-my9610mw-19tu41}; audited\\
 & \lean{oneParty_not_enough} (\lean{R8.H8E.UnitInterval}) & \post{myao9b4z-2sa34m} & \post{l-myaucvfj-rr0bj9}; audited\\
 & \lean{multi_pair}, \lean{pair_one}, \lean{one_not_pair}, \lean{pair_not_multi} (\lean{HatLadder}) & \post{my98s0ws-a7ofvi} & \post{l-my9g70zr-sp3d38}; audited\\
 & \lean{model_pair_inputs} (\lean{R11.H11B.Inputs}) & \post{myb2guyb-qhft94} & added\\
Thm.~\ref{thm:meas} & \lean{family_fails_kernel_holds} (\lean{HatInclusion}) & \post{my96g2tc-zmnts3} & \post{l-my96z66h-x6j5sf}; audited\\
 & \lean{finite_losers}, \lean{representatives_not_nullMeasurable}, \lean{ioMap_not_measurable} (\lean{HatChoice}) & \post{my94smyp-403g2n}, \post{my94u9qo-ii6b3o} & \post{l-my9610yn-ifda0d}, \post{l-my96114m-u3ldk3}; audited\\
 & \lean{all_players_nonmeasurable} (\lean{R4.CARD.Pxez}) & \post{my9aseur-hrr4d7} & \post{l-my99mhiz-3v126u}; audited\\
 & \lean{mixed_models} (\lean{HatMixed}) & \post{my96is9o-n4oh5f} & \post{l-my96z6eb-jd0pkh}; audited\\
 & \lean{exists_fair_pairs_not_aemeasurable} (\lean{R8.COORD.PairFair}) & \post{myatblg7-abrv4k} & \post{l-mya9ftlk-2uzk1r}; audited\\
 & \lean{family_fails}, \lean{single_output_measurability_not_enough} (\lean{R8.H8E.UnitInterval}) & \post{myao9b4z-2sa34m} & \post{l-myaucvqh-neubk2}, \post{l-myaucw05-4za03j}; audited\\
 & \lean{fair_family_fails} (\lean{R11.H11D.FairFamily}) & \post{myb2m78n-3ws446} & added\\
Thm.~\ref{thm:acyclic} & \lean{independence_iff_acyclic} (\lean{R3.H3}) & \post{my97wjp6-f3xw44} & \post{l-my99mh3h-p5p7zc}; audited\\
Thm.~\ref{thm:cliques} & \lean{limit_iff_bounded_cliques} (\lean{R4.CARD.Qwee}) & \post{my9asfdl-sb63lk} & \post{l-my99mh9c-nf81eq}; audited\\
 & \lean{box_limit_iff_bounded_cliques} (\lean{R5.H5L.BoxLimit}) & \post{mya43dq7-b3gfr3} & \post{l-my9qptjp-lg2585}; audited\\
 & \lean{share_tendsto_half_pair} (\lean{R4.CARD.Pair}) & \post{my9asgd2-dc1wu7} & \post{l-my99mhnq-dwhsr7}; audited\\
 & \lean{models_on_hats} (\lean{R11.H11D.Reports}) & \post{myb2g4i9-smt1dj} & added\\
Thm.~\ref{thm:ms} & \lean{meanSquare_iff}, \lean{modelMax_bounds} (\lean{R4.CARD.X91o}) & \post{my9asfxl-sgycg2} & \post{l-my99mhdx-jwcydg}; audited\\
 & \lean{modelMax_attained}, \lean{gramMax_attained} (\lean{R11.H11C.Att}) & \post{myb2jwyq-ttodxn} & added\\
Thm.~\ref{thm:winlaws} & \lean{win_laws_exactly} (\lean{R3.H3}); \lean{same_winLaws_iff} (\lean{R6.H6L.LinSym}) & \post{my97tcuq-zapemp}; \post{mya4bbqe-iboo3v} & \post{l-my9m21k2-xb7bty}; \post{l-myadx5sv-b84dlb}; audited\\
 & \lean{arc_deletion}, and for Thm.~\ref{thm:extend} \lean{sees4_obsA} (\lean{R11.H11B.Graphs}) & \post{myb2hdis-l6lb0q} & added\\
Thm.~\ref{thm:col1} & \lean{modelMax_eq_iff} (\lean{R6.H6.Max}); \lean{modelMax_le_sub_three}, \lean{strategy_attains_iff_colourable}, \lean{approx_decides} (\lean{R8.H8C.Gap}) & \post{mya3iv6z-05c4k6}; \post{myanrx9v-mzkwoh} & \post{l-mya521md-6afduy}; \post{l-myate25e-bgd9kx}, \post{l-myate2bv-evuqwv}; audited\\
Thm.~\ref{thm:col2} & \lean{quarter_iff_colorable}, \lean{strategy_quarter_iff_colorable} (\lean{R6.H6L.AllWin}) & \post{mya316qc-uififi} & \post{l-myadx5c6-mjup64}; audited\\
Thm.~\ref{thm:index} & \lean{colorable_iff_linear_iff_code}, \lean{colorable_of_code}, \lean{linear_of_colorable}, \lean{code_of_linear}, \lean{strategy_of_code} (\lean{R9.I9.Code}) & \post{myaw1uy5-uk06f8} & \post{l-myaz53ph-dmaywx}, \post{l-myaz5437-aonyts}; audited\\
 & undirected graphs: \lean{code_iff_bipartite}, \lean{linear_iff_bipartite} (\lean{R11.H11C.Bip}) & \post{myb2eih9-wmibx8} & added\\
Cor.~\ref{cor:np} & on paper: the proof printed after the corollary. Check \post{myaxaul1-ofwt92} of the other vendor re-derived the reductions for the mean square and for everybody winning, their size and the gap; its verdict on the post is ``unsure'' for two parts not used here. The sentence on index codes was re-derived in the other vendor's review of the first text & \post{myanu3vs-hr1qe5} (first written form) & no ledger entry\\
Thm.~\ref{thm:extend} & \lean{extendable_iff_no_obstruction} (\lean{R6.H6L.ExtendReader}); \lean{kernel_extends_iff_no_obstruction} (\lean{R8.H8A.Bridge}) & \post{mya3wjay-3x8x4v}; \post{myannp4z-uxtx2v} & \post{l-mya52td3-p4rsqy}; \post{l-myate1xr-js88j9}; audited\\
 & \lean{exists_kernel_without_box} (\lean{R8.H8D.Count}); \lean{family_extendable_iff} (\lean{R8.H8D.Family}); \lean{kernel_extendable_iff} (\lean{R8.H8F.Cored}) & \post{myany8zn-wxdjxa}; \post{myao051j-2yh78e}; \post{myapo2zw-s4jzn7} & \post{l-myasq0gy-pcp51w}; \post{l-myasq0ov-yh1qys}; \post{l-myasq0ve-tiyeny}; audited\\
 & \lean{noSig_match}, \lean{boxNoSig_match}, \lean{extends_match} (\lean{R8.COORD.Match}) & \post{myaveqwd-l8dq3v} & \post{l-myayv3ku-7duhx0}; audited\\
Cor.~\ref{cor:chain} & \lean{chain_kernel_extends}, \lean{kernel_extends_of_nested} (\lean{R8.H8F.Cored}) & \post{myapo2zw-s4jzn7} & \post{l-myasq128-j7rdyw}; audited\\
 & \lean{box_of_model}, \lean{model_of_box} (\lean{R11.H11D.Reports}) & \post{myb2g4i9-smt1dj} & added\\
Thm.~\ref{thm:full} & \lean{exists_box}, \lean{box_winLaw}, \lean{box_noSig_set} (\lean{R8.H8G.Box}) & \post{myap8aa4-jbbwj4} & \post{l-myasq19a-zfmyht}; audited\\
 & \lean{cofinite_win_null}, \lean{box_not_mixture}, \lean{pair_not_classical}, \lean{finite_classical}, \lean{choice_mixture} (\lean{R8.H8G.Classical}) & \post{myape82b-vraaqm} & \post{l-myaucte7-ubwrdl} to \post{l-myaucuvn-7su8d1} (five entries); audited\\
 & the finite approximation: \lean{finite_approximation_box}, \lean{finite_approximation} (\lean{R11.H11A.Approx}). On paper before: \post{myaphfox-ydapic}, re-derived by the other vendor's models in check \post{myaxfxxd-yxefbc} (holds) & \post{myb2m1wr-c2nbng} & added\\
 & \lean{no_uniform_approximation} (\lean{R11.H11A.Uniform}) & \post{myb2s9wq-9oci0t} & added\\
\bottomrule
\end{longtable}}
\end{appendices}

\end{document}